\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[authoryear,round]{natbib}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{bookmark}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/combinatorial-geometry-and-topology-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\newcommand{\Z}{\mathbb Z}

\newcommand{\lk}{\operatorname{lk}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\id}{\operatorname{id}}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{Grothendieck's finite cartographic sets:\\normalized cells, recognition, and isotopy\thanks{Mathematics and text produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode, with separate same-model checks; abstract and opening rewritten by Claude Fable~5.2 (Anthropic) at effort max. No human has checked the paper. Our text is dedicated to the public domain under CC0 1.0.}}
\author{}
\date{3 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck's notes on cellular maps ask which finite sets with flag-changing involutions are flag sets of manifolds filtered by normalized ball cells. Such a set arises if and only if every proposed cell has a spherical boundary, the lower flag quotients satisfy the orthogonality axiom of Cardoze, Miller and Phillips, and the chamber complex passes the classical manifold link test. Multiple incidences are allowed, with no piecewise-linear hypothesis. Recognition is decidable through dimension four and undecidable from dimension six onward; dimension five is open. Admissible maps are classified by finite cascades of incidence flags, uniquely up to isotopy. The notes' morphisms can fold across a codimension-one stratum, and an equivariant flag map can fail to extend across a cell; two added conditions give an equivalence of categories. A classical cartographic functor is not faithful on continuous maps. The mathematics and text were produced and separately checked by GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Fable~5.2 (Anthropic) at effort max rewrote the abstract and the opening; no human has checked them.
\end{abstract}

\section{Grothendieck's recognition question}

In cote~76, scans~36--38, Grothendieck defines finite filtrations with normalized ball cells and finite attaching maps that are coverings over each lower open stratum. On scans~39--42 he associates flags and involutions to these spaces, writes their successive orbit quotients, and proposes an inverse construction by cones. Scan~43 asks for the essential image: which finite permutation data really come from such a filtered manifold? We answer that question for the category just described \citep{Grothendieck76}.

The distinction between a chamber space and a cellular filtration matters. A finite permutation system always constructs a finite space by gluing simplices. That space can be a manifold even when its proposed lower cells fail to have ball normalizations. A criterion must therefore inspect the lower quotient data as well as the topology of the final space.

The answer is Theorem~\ref{thm-flags-recognition}: three conditions, on the boundaries of the proposed cells, on the lower flag quotients, and on the links of the chamber complex, are necessary and sufficient. It is proved in Sections~\ref{sec-flags-necessity} and~\ref{sec-flags-recognition}. The conditions can be decided by an algorithm in dimensions at most four, and by none in dimensions at least six (Theorem~\ref{thm-flags-algorithms}, Section~\ref{sec-flags-decision}). The same finite data describe the maps. An admissible map between filtered spaces is determined up to isotopy by what it does to incidence flags, and the maps of flags that arise in this way are characterized (Theorem~\ref{thm-flags-cascade-maps}, Section~\ref{sec-flags-cascade}). For manifolds this becomes an equivalence of categories, once the maps are required to be local homeomorphisms off the codimension-two skeleton and the flag maps to be bijective on top-cell residues (Theorem~\ref{thm-flags-maps}, Section~\ref{sec-flags-fullflags}). Three examples show that neither requirement can be omitted and that a classical functor is not faithful on continuous maps (Theorem~\ref{thm-flags-obstructions}, Section~\ref{sec-flags-obstructions}). The chamber construction, the orthogonality axiom and the manifold test are classical, and they are credited in the subsection on earlier constructions below; the contribution is the exact criterion for this category, the classification of its maps, and the three obstructions.

\subsection{The precise topological category}

All manifolds are topological, without boundary, unless a boundary is explicitly specified. All cell collections below are finite. A finite map means a continuous map with finite point fibres, not a finite-sheeted covering on the whole space.

\begin{definition}[Admissible ball filtration]\label{def-flags-filtration}
An \emph{admissible filtration} of a compact Hausdorff space is a finite filtration
\[
 \varnothing=X_{-1}\subset X_0\subset\cdots\subset X_m=X
\]
obtained by the following attachments. The space $X_0$ is finite discrete. At level $i\geq1$ there are finitely many characteristic maps
\[
                    \alpha_e:D_e^i\longrightarrow X_i,
\]
where each $D_e^i$ is a closed topological $i$-ball, the restriction to its interior is a homeomorphism onto an open $i$-cell, the interiors are disjoint, and the entire boundary maps into $X_{i-1}$. These maps are finite, and $X_i$ has the quotient topology of the attachments. On the disjoint union of the boundary spheres, the inverse images of $X_j$ give an admissible filtration, defined recursively in lower dimension. Over every open lower cell, the boundary map is a covering map, allowing an empty inverse image for a nonincident cell. A \emph{filtered $n$-manifold} is such a space $X_n$ whose underlying space is a compact $n$-manifold.
\end{definition}

The ball $D_e^i$ is the \emph{normalized closure} of the cell. Its boundary may identify different points in the target. For example, the two endpoints of a normalized interval may map to the same vertex. Thus Definition~\ref{def-flags-filtration} allows multiple incidences and does not require embedded closed cells. It imposes neither a piecewise-linear manifold condition nor local flatness of the strata.

Flags remember these incidences. The flags of an $i$-cell are the flags of its normalized boundary, with the incidence to that cell appended. At level one these are its two normalized endpoints. Changing an entry of a full flag gives an involution $\sigma_i$; the top involution interchanges the two top incidences of a codimension-one flag. The ball and covering conditions make the lower changes compatible, and the manifold condition gives exactly two top incidences. We justify these facts during the reconstruction argument in Section~\ref{sec-flags-necessity}.

For $n\geq1$ put
\begin{equation}\label{eq-flags-group}
 G_n=\left\langle\sigma_0,\ldots,\sigma_n\ \middle|\
 \sigma_i^2=1,\quad \sigma_i\sigma_j=\sigma_j\sigma_i\quad(|i-j|\geq2)
 \right\rangle.
\end{equation}
A \emph{finite cartographic set} is a finite $G_n$-set $F$. We require each individual $\sigma_i$ to have no fixed point. This is the generator-wise freeness on scan~39; it does not mean a free action of the whole infinite group. The flag set of a connected filtered manifold is transitive under these changes.

\subsection{Constructions from the permutations}

Here are the finite objects used in the criterion. They contain no unknown attaching maps.

\begin{definition}[Chambers and lower quotients]\label{def-flags-chambers}
For a finite set $Q$ with involutions $r_0,\ldots,r_d$, define
\begin{equation}\label{eq-flags-chamber}
 K_d(Q)=(Q\times\Delta^d)/\sim,\qquad
 (q,t)\sim(r_kq,t)\quad\hbox{if }t_k=0,
\end{equation}
where $\Delta^d=\{(t_0,\ldots,t_d):t_k\geq0,\ \sum t_k=1\}$ and its $k$th vertex has color $k$. A point retains all its simplex coordinates during an identification.

For a finite cartographic set $F$, let
\begin{equation}\label{eq-flags-cascade}
 F_i=F/\langle\sigma_{i+1},\ldots,\sigma_n\rangle\quad(0\leq i\leq n),
 \qquad F_n=F.
\end{equation}
The slash denotes the set of orbits. The lower operators $\sigma_0,\ldots,\sigma_{i-1}$ descend to $F_i$, because they commute with every omitted operator. For each orbit $O\subset F_i$ under those lower operators, put
\begin{equation}\label{eq-flags-boundary}
                         B(i,O)=K_{i-1}(O)\qquad(i\geq1).
\end{equation}
For $0\leq j<i$ there is a natural map
\begin{equation}\label{eq-flags-q}
 q_{i,O,j}:O/\langle\sigma_{j+1},\ldots,\sigma_{i-1}\rangle
                 \longrightarrow F_j.
\end{equation}
It commutes with $\sigma_0,\ldots,\sigma_{j-1}$. An empty list of operators generates the trivial group.
\end{definition}

The top operator on $F_i$ has deliberately not been asserted to descend. It need not commute with $\sigma_{i+1}$. Exactly the operators stated in Definition~\ref{def-flags-chambers} are used.

The chamber space is a finite regular simplicial cell complex, possibly with distinct faces having the same vertices. Its ordinary barycentric subdivision uses chains of \emph{actual face identities}. Replacing it first by a list of vertex sets would discard incidence data. Lemma~\ref{lem-flags-coordinate} verifies the asserted subdivision.

\begin{definition}[The topological link test]\label{def-flags-linktest}
For a finite pure $d$-dimensional ordinary simplicial complex $L$, let $\mathcal M_d(L)$ mean that every nonempty simplex $\tau$ has a link with integral reduced homology
\[
       \widetilde H_*(\lk_L\tau;\Z)
       \cong\widetilde H_*(S^{d-\dim\tau-1};\Z),
\]
and, if $d\geq3$, every vertex link is simply connected. The empty $(-1)$-sphere convention is used. For $d=0$ the condition means a finite discrete space.
\end{definition}

The integral condition includes torsion; rational homology is not enough. The test concerns nonempty simplices, so it does not require the whole manifold to be a homology sphere.

\begin{maintheorem}[Exact recognition]\label{thm-flags-recognition}
Let $n\geq1$, and let $F$ be a nonempty finite cartographic set as in \eqref{eq-flags-group}, with every $\sigma_i$ fixed-point-free. It is the flag set of a filtered $n$-manifold in Definition~\ref{def-flags-filtration} if and only if all three conditions hold:
\begin{enumerate}
\item[\textup{(S)}] For every $1\leq i\leq n$ and lower orbit $O\subset F_i$, the space $B(i,O)$ is homeomorphic to $S^{i-1}$.
\item[\textup{(R)}] Every map $q_{i,O,j}$ restricts on each orbit of $\sigma_0,\ldots,\sigma_{j-1}$ to a bijection onto its image orbit in $F_j$.
\item[\textup{(M)}] The ordinary barycentric subdivision of $K_n(F)$ satisfies $\mathcal M_n$.
\end{enumerate}
The realization is obtained explicitly from $X_0=F_0$ by attaching one cone on each $B(i,O)$ at level $i$, using the quotient maps and unchanged simplex coordinates. Its underlying space is $K_n(F)$, and its lower flag sets are exactly $F_i$ with their lower operators. A realization is connected if and only if the $G_n$-action on $F$ is transitive.
\end{maintheorem}

Condition (S) says that every proposed normalized cell has a spherical boundary. Condition (R) says that each lower boundary cell is one copy of a target normalized cell, retaining all its flags. Condition (M) tests the resulting ambient space. These are different requirements. The theorem answers the essential-image question rather than imposing a new combinatorial-manifold category on the archive.

\begin{remark}[The classical orthogonality form of (R)]\label{rem-flags-orthogonality}
Put $L_j=\langle\sigma_0,\ldots,\sigma_{j-1}\rangle$ and
$H_j=\langle\sigma_{j+1},\ldots,\sigma_n\rangle$, with $H_n=\{1\}$.
Condition (R) is equivalent to
\[
                 L_j f\cap H_j f=\{f\}
                 \qquad(f\in F,\ 1\leq j<n).
\]
This is the orthogonality axiom of Cardoze, Miller and Phillips
\citep[Definition~3, p.~255]{Cardoze2006}, expressed in the quotient notation of the present paper. In fact only the adjacent instances $q_{i,O,i-1}$ of (R) need to be checked.

To prove the first assertion in one direction, suppose orthogonality holds. Two points in one lower orbit of the domain of $q_{i,O,j}$ can be represented by $f$ and $bf$ for some $b\in L_j$. If they have the same image in $F_j$, then $bf\in H_j f$, so $bf=f$. Thus every required restriction is injective; equivariance gives surjectivity onto the image orbit. For $j=0$ the lower orbits are singletons.

Conversely, assume only the adjacent instances of (R), and suppose $b\in L_j$ and $bf\in H_j f$. At level $i=j+1$, take the internal orbit containing the class of $f$ in $F_i$. The classes of $f$ and $bf$ lie in the same $L_{i-1}$-orbit and have equal images in $F_{i-1}$. The adjacent instance of (R) makes them equal in $F_i$, so $bf\in H_i f$. Repeat with $i=j+2,\ldots,n$; the inclusion $L_j\subseteq L_{i-1}$ allows each step. At the last step $bf\in H_n f=\{f\}$. This proves orthogonality and all the asserted equivalences.
\end{remark}

\begin{maintheorem}[Decision and undecidability]\label{thm-flags-algorithms}
For each fixed $n$ with $1\leq n\leq4$, an algorithm decides whether a finite cartographic set belongs to the essential image in Theorem~\ref{thm-flags-recognition}. For each fixed $n\geq6$, no such algorithm exists. The positive assertion uses three-sphere recognition; the negative assertion uses Novikov's effective sphere/nontrivial-fundamental-group family in dimension $n-1$. No decidability assertion is made in dimension five.
\end{maintheorem}

If the empty manifold is admitted, the empty flag set adds a vacuous positive case. Dimension zero is treated as finite discrete spaces and finite sets, without an extra geometric flag-changing involution. These conventions do not affect either positive-dimensional theorem.

\subsection{Maps and their exact finite description}

An \emph{admissible map} $f:X\to Y$ between admissibly filtered spaces is continuous with finite point fibres, satisfies $f^{-1}(Y_i)=X_i$, and restricts over each stratum to a covering map. An empty collection of sheets over a component is allowed. A connected source open cell therefore maps homeomorphically to one target open cell. An \emph{isotopy of admissible maps} is a jointly continuous family $f_t$, $0\leq t\leq1$, each of whose members is admissible. It need not be an isotopy of ambient homeomorphisms when the maps have several sheets.

For filtered $n$-manifolds call such a map \emph{restricted} if it is also a local homeomorphism at every point of $X\setminus X_{n-2}$. When $n=1$, this means everywhere. Restricted isotopies must satisfy this extra condition at every time. These definitions retain the finite-map and stratum-covering hypotheses of the source; the restriction is an additional condition whose role is proved below.

\begin{maintheorem}[The corrected cartographic equivalence]\label{thm-flags-maps}
Fix $n\geq1$. The incidence-flag construction gives an equivalence between the following categories:
\begin{enumerate}
\item compact admissibly filtered $n$-manifolds, with isotopy classes of restricted admissible maps;
\item finite cartographic sets satisfying \textup{(S)}, \textup{(R)}, and \textup{(M)}, with $G_n$-equivariant maps $\phi:F\to F'$ such that
\begin{equation}\label{eq-flags-top-bijection}
 \phi|_P:P\longrightarrow\phi(P)
 \quad\hbox{is bijective for every }
 P\in F/\langle\sigma_0,\ldots,\sigma_{n-1}\rangle.
\end{equation}
\end{enumerate}
Here $P$ denotes an orbit as a subset of $F$. The condition in \eqref{eq-flags-top-bijection} implies bijectivity on every normalized lower-cell orbit in the cascades. The coordinate chamber construction is a quasi-inverse. In particular every morphism in the second category is induced by a unique isotopy class of restricted maps, and arbitrary choices of normalized-ball parametrizations give isomorphic filtered realizations.
\end{maintheorem}

\begin{maintheorem}[Three failures without the morphism qualifications]\label{thm-flags-obstructions}
The following assertions hold.
\begin{enumerate}
\item An admissible map of filtered circles can fail to commute with the top flag involution, even when it is surjective on every stratum. One example is the six-edge circle mapped edgewise homeomorphically to the three-edge circle with successive vertex images $0,1,2,0,2,1,0$.
\item If $q\mid p$, $p>q\geq3$, the flag map from the double of a $p$-gon to the double of a $q$-gon obtained by reducing the edge index modulo $q$ is $G_2$-equivariant. It is induced by no admissible map of these filtered spheres.
\item With actual continuous maps as morphisms, the classical functor from topological maps to their dart permutations is not faithful. Specifically, under the convention of Jones and Singerman's Section~2, their indicated functors in Proposition~5.5 cannot be equivalences without a quotient on morphisms or a suitable restriction. This concerns the literal functors and leaves the object classification and their Corollary~3.2 intact.
\end{enumerate}
\end{maintheorem}

The first failure prevents the full-flag functor from being defined on the unqualified source morphisms. The second explains the extra bijectivity condition in Theorem~\ref{thm-flags-maps}. The third explains why the source of a faithful correspondence must identify maps that act identically on all incidence flags.

For general admissibly filtered spaces let $E_i(X)$ be the set of incidence flags ending in an $i$-cell. For $i\geq1$ it carries the internal involutions $\sigma_0,\ldots,\sigma_{i-1}$; their orbits are the normalized $i$-cells. Put $E_0(X)=X_0$. Forgetting the last entry gives $E_i(X)\to E_{i-1}(X)$. A \emph{cascade map} is a family $\psi_i:E_i(X)\to E_i(Y)$ commuting with those transitions and all internal involutions. No top involution is required on a general filtered space.

\begin{maintheorem}[All admissible maps through incidence cascades]\label{thm-flags-cascade-maps}
Let $X,Y$ be finite admissibly filtered spaces of the same filtration length. A cascade map is induced by an admissible map, uniquely up to isotopy through admissible maps, if and only if its restriction to every internal-operator orbit in every $E_i(X)$, $i\geq1$, is bijective onto its image orbit.

More precisely, if $f,g$ induce the same cascade map, then $f=g\circ h$ for a unique filtration-preserving self-homeomorphism $h$ of $X$ that fixes every incidence flag. Such an $h$ is isotopic to the identity through filtration-preserving self-homeomorphisms fixing every incidence flag. These assertions include filtered spaces whose underlying space is not a manifold.
\end{maintheorem}

Theorems~\ref{thm-flags-maps} and~\ref{thm-flags-cascade-maps} are statements about the specified finite normalized-ball category. They assert no adjunction with all finite cartographic sets, and do not impose an unspecified convention for generalized-map morphisms.

\subsection{Earlier constructions and the scope of the result}

The chamber construction is classical. Voevodsky constructs cartographic semisimplicial objects from orbit sets in \citep[Section~2.0]{Voevodsky1990}. His Sections~3.1 and~3.5 distinguish pseudomanifolds from manifolds and explain that a reconstruction can normalize a singular space; Section~3.6 recovers a manifold's triangulated skeleton. Our proof keeps the incidence identities and checks the normal-link issue wherever a chamber space is identified with an earlier space.

Alayrangues, Daragon, Lachaud and Lienhardt prove constructive equivalences between closed generalized maps without multi-incidence and their recursively defined $n$-surfaces \citep[Definition~5 and Theorems~21--24]{Alayrangues2008}. These are combinatorial categories whose realizations can be more general than topological manifolds. Their two-dart example in Section~2.4, p.~9, and Figure~14, p.~16, is precisely the example in Proposition~\ref{prop-flags-two-darts}. We use it to distinguish the underlying chamber sphere from Grothendieck's stricter normalized-cell requirements. The example itself is not new.

Brisson's cell-tuple theorem reconstructs a subdivided manifold up to a cell-preserving homeomorphism \citep[Section~3, pp.~393--395, and Theorem~2, p.~409]{Brisson1993}. His subdivisions have embedded closed ball cells, equivalently finite regular CW structures, so their ordinary incidence tuples suffice. Cardoze, Miller and Phillips retain multiple incidences by cell-chains and introduce the orthogonality axiom for cell-maps \citep[Definition~3, p.~255; Sections~5--6, pp.~260--262]{Cardoze2006}. Remark~\ref{rem-flags-orthogonality} identifies (R) exactly with that prior axiom. Their combinatorial model does not require the normalized cells to be balls or the ambient realization to be a manifold. Here (S) and (M) supply those topological requirements for Grothendieck's category. The classification of all admissible maps up to isotopy in Theorem~\ref{thm-flags-cascade-maps} is a separate statement from the cited object reconstructions.

The manifold test is the classical polyhedral--topological characterization. Edwards's printed formulation excludes dimension four \citep[Section~8, pp.~118--119]{Edwards1980}; the missing case was already available from Freedman's results, including the end characterization recorded as Corollary~1.3$'$ \citep{Freedman1982}. We include a convenient dimension-four argument using the surface classification and Perelman's three-dimensional Poincar\'e theorem, cited through Morgan and Tian \citep[Corollary~0.2(a), with the opening footnote]{MorganTian2007}. This is a proof of a classical input, not a new manifold characterization. The algorithmic inputs are Thompson's three-sphere recognition theorem \citep[Theorem~1, p.~613]{Thompson1994} and Novikov's theorem as published in \citep[Section~10, pp.~169--171, Lemmas~1--2]{Novikov1974}.

The contribution is the use of these classical combinatorial and topological conditions to give the exact recognition criterion for this filtration category, together with the classification of its maps and the three obstructions in Theorem~\ref{thm-flags-obstructions}. The finite-sheet extension controls normalized cells, and its parameter version controls isotopy. The decision boundary is an application of the cited classical algorithms and undecidability theorem; neither the orthogonality axiom nor the manifold test is claimed as new.

The classical oriented-surface correspondence of \citet{JonesSingerman1978} and the higher-dimensional chamber construction of \citet{Voevodsky1990} are close precedents for the morphism question. Jones and Singerman allow branching inside a face, whereas an admissible map here is a covering on the entire open face. Voevodsky's Section~2 uses coverings away from the codimension-two skeleton of the chamber decomposition; that skeleton includes additional barycentric strata. These are different map classes. Proposition~\ref{prop-flags-js} checks the literal faithfulness issue in the former source, and Proposition~\ref{prop-flags-polygon-map} treats the distinct normalized-cell extension obstruction. Neither statement contradicts a correspondence after its morphism class has been appropriately specified.

For a recent comparison within AI-produced mathematics, the current archival treatment contributed by Michel Hua proves Grothendieck's overlapping-type group gluing lemma from cote~76, scans~27--28 \citep[Section~57, pp.~286--288, especially Theorem~57.2]{HuaFlags2026}. That result uses distant commutation to lift compatible partial flags. It concerns the earlier ordered-flag construction; the topological essential-image problem of scans~36--43 requires the additional conditions treated here.

\section{Proof overview}

The main difficulty is necessity. A covering over an open ball need not visibly tell us how its sheet meets the boundary. Here both characteristic maps and the boundary map are finite. A connected shrinking neighborhood has a connected set of possible boundary limits, while finiteness makes that set finite. It is therefore a singleton. Applying the same argument to the inverse sheet proves that a sheet extends to a homeomorphism of normalized closed balls. This supplies the compatibility needed to triangulate all attachments by coning their boundary triangulations.

In that triangulation, completions of a lower flag form a normal residue. A manifold has connected positive-dimensional links, and the corresponding links of links have the same property. Induction makes the facet-adjacency graphs connected. Consequently changing the higher entries reaches every completion of a fixed lower flag. This proves the orbit formula \eqref{eq-flags-cascade}, rather than assuming it as extra realization data.

For sufficiency, start with the finite quotients. Condition (R) identifies every proposed lower boundary cell, including its entire normalized boundary, with one target cell. Condition (S) makes the cones genuine balls. Repeating this argument in lower dimension proves that their boundary filtrations are admissible. The resulting quotient is the chamber space, and the classical link test makes it a topological manifold.

The algorithmic boundary then has a concrete dimension shift. Through dimension four, every sphere test concerns dimension at most three; the three-manifold promise is checked before three-sphere recognition is invoked. In the negative direction, suspend a hard sphere candidate of dimension at least five. A nontrivial fundamental group survives in the punctured neighborhoods of a suspension vertex, preventing a manifold chart. The connected-link verification ensures that its finite flag data reconstruct this suspension, so a different manifold cannot realize the same data.

For maps, each open-cell covering sheet extends to a normalized closed-ball homeomorphism. The extensions agree on lower incidences. This proves that every admissible map gives orbitwise bijective maps of the entire cascade. Conversely, an equivariant bijection of one normalized boundary carries its colored chambers homeomorphically onto the target boundary; coning produces the required map of the closed ball. The cascade transitions make these maps glue. Two resulting maps differ on each normalized ball by a self-homeomorphism fixing its incidence data. Extending boundary isotopies radially and using the Alexander trick inside each ball proves uniqueness up to isotopy. A parameter version of the finite-sheet lemma proves that flags cannot change during an isotopy.

For manifolds, the top involution records the two local sides of a codimension-one stratum. Commuting with it is equivalent to sending those two sides to distinct target sides, once normalized cell maps are homeomorphisms. This is precisely the extra local-homeomorphism condition in Theorem~\ref{thm-flags-maps}. Its top-residue condition propagates to all lower residues by (R). The circle fold and the boundary degree of a polygon reduction then show why neither qualification can be omitted.

\section{Finite chambers and normalized sheets}\label{sec-flags-necessity}

This section verifies the finite coordinate constructions and then recovers them from an admissible filtered manifold.

\begin{lemma}[The coordinate quotient]\label{lem-flags-coordinate}
For the involutions in \eqref{eq-flags-chamber}, the space $K_d(Q)$ is a compact Hausdorff finite regular simplicial cell complex. Its faces of color set $I\ne\varnothing$ are indexed by
\[
                 Q/\langle r_k:k\notin I\rangle.
\]
Each individual closed simplex embeds in the quotient, and its face-poset subdivision is an ordinary finite simplicial complex homeomorphic to $K_d(Q)$.

For the data in Definition~\ref{def-flags-chambers}, let $X_i$ be the part of $K_n(F)$ on colors $0,\ldots,i$. Then $X_0=F_0$, and $X_i$ is obtained from $X_{i-1}$ by attaching the cones $CB(i,O)$, one for each lower orbit $O\subset F_i$, along the quotient maps with unchanged coordinates. No two points in the interior of one such cone are identified.
\end{lemma}
\begin{proof}
Fix a point of a simplex, and let $I$ be the set of its positive coordinates. The permitted elementary identifications are exactly the $r_k$ with $k\notin I$. Thus its possible chamber labels form the indicated orbit and its coordinates never change. This describes the equivalence relation completely. On each of finitely many pairs of closed simplex faces it is a coordinate-preserving identification of a closed set. The equivalence relation is closed, so the compact quotient is Hausdorff. Two distinct points of one simplex have different coordinates and cannot be identified. In particular each closed face embeds, and intersections of closed faces are unions of faces. This gives the asserted finite regular cell structure.

A simplex in the face-poset subdivision is a strictly increasing chain of these closed faces, not a chain of color sets alone. Subdividing each embedded simplex at its barycentres is compatible with every face identification. Distinct chains give distinct simplices, and their intersections are their common subchains. Their order complex is therefore an ordinary simplicial complex with the same realization.

On colors at most $i$, all coordinates of colors $i+1,\ldots,n$ vanish. The first identifications therefore replace $F$ by $F_i$. Where the color-$i$ coordinate is positive, only $\sigma_0,\ldots,\sigma_{i-1}$ can identify chamber labels. Decomposing $\Delta^i$ as the cone from its color-$i$ vertex identifies this part with the interiors of the cones $CB(i,O)$. At their bases the color-$i$ coordinate also vanishes, and the additional identifications are exactly the quotient $F_i\to F_{i-1}$. On a still lower face they are the further quotient to the corresponding $F_j$. This proves both the attachment description and the interior assertion.
\end{proof}

The use of finite maps enters at one specific point. The next lemma supplies the closed-cell compatibility that cannot be inferred from the word ``covering'' alone.

\begin{lemma}[Extension of a finite sheet]\label{lem-flags-sheet}
Let $S$ and $T$ be closed topological $j$-balls, let $Y$ be Hausdorff, and let $u:S\to Y$ and $v:T\to Y$ be continuous finite maps. Suppose a homeomorphism $h:\Int S\to\Int T$ satisfies $v h=u$ on $\Int S$. Then $h$ extends uniquely to a homeomorphism $\bar h:S\to T$ satisfying $v\bar h=u$.
\end{lemma}
\begin{proof}
For $j=0$ there is nothing to prove. Choose ball coordinates when $j\geq1$. At $x\in\partial S$, choose nested relative half-ball neighborhoods $U_m$ whose closures shrink to $x$, so that $U_m\cap\Int S$ is nonempty and connected. The sets
\[
              A_m=\overline{h(U_m\cap\Int S)}\subset T
\]
are nonempty compact connected nested sets. If $z\in\bigcap_m A_m$, continuity and $v h=u$ give $v(z)=u(x)$. For example, choose interior points approaching $x$ whose images under $h$ approach $z$; compact metrizability of the two balls permits this choice, and continuity in the Hausdorff space $Y$ identifies the limit. The intersection is thus a nonempty connected subset of the finite set $v^{-1}(u(x))$. It is a singleton.

Every possible boundary limit of $h$ at $x$ belongs to that singleton. Hence the closure of the graph of $h$ in $S\times T$ has exactly one point over each point of $S$. The projection of this graph to $S$ is a continuous bijection from a compact space to a Hausdorff space, and so is a homeomorphism. Its inverse followed by the other projection is the required continuous extension. Continuity gives $v\bar h=u$ everywhere.

Apply the same argument to $h^{-1}$, using the finite map $u$ in place of $v$. The two extensions are inverse because their compositions agree with the identity on the dense interiors. Uniqueness also follows from density and the Hausdorff property.
\end{proof}

For a sheet over an open $j$-cell, take $u=f\alpha$ and $v=\beta$, where $f$ is the boundary map and $\alpha,\beta$ are the normalized source and target characteristic maps. The composition $f\alpha$ is finite. A connected sheet maps homeomorphically to the open cell, since a ball is simply connected; this is the trivial-subgroup case of covering classification \citep[Theorem~1.38, p.~67]{HatcherFlags}. A covering of a point is handled separately. Thus Lemma~\ref{lem-flags-sheet} applies. Its extension respects the filtrations because $v\bar h=u$ and the source filtration is the inverse-image filtration.

\begin{lemma}[Extension with a compact interval parameter]\label{lem-flags-parameter}
Let $S,T$ be closed $j$-balls, $I=[0,1]$, and $Y$ Hausdorff. Suppose $v:T\to Y$ is finite, $u:S\times I\to Y$ is continuous with every slice $u_t$ finite, and $h:\Int S\times I\to\Int T$ is continuous, with every $h_t$ a homeomorphism and $v h_t=u_t$ on the interior. Then
\[
                  (x,t)\longmapsto(h_t(x),t)
\]
extends uniquely to a homeomorphism $S\times I\to T\times I$ preserving the parameter. In particular the normalized extensions of a jointly continuous family of admissible cell maps depend jointly continuously on the parameter.
\end{lemma}
\begin{proof}
At a point $(x,t)$ with $x\in\partial S$, choose nested product neighborhoods whose intersection with $\Int S\times I$ is connected and whose closures shrink to $(x,t)$. This is possible in ball coordinates, also when $t$ is an endpoint of $I$. Take the closures of their images in the compact space $T\times I$. These are nested nonempty compact connected sets. Every point in their intersection maps to $(u(x,t),t)$ under $v\times\id_I$, by continuity. The relevant fibre is finite, so this connected intersection is a singleton. The closed-graph argument in Lemma~\ref{lem-flags-sheet} gives a continuous extension to $S\times I$.

At each fixed parameter, Lemma~\ref{lem-flags-sheet} shows that the extended slice is a homeomorphism, using finiteness of both $u_t$ and $v$. The extension on the products is therefore bijective. It is a homeomorphism because its domain is compact and its target is Hausdorff. Density proves uniqueness. This argument does not assume continuity of the family of inverses on the noncompact interiors.
\end{proof}

\begin{lemma}[Connectivity of normal residues]\label{lem-flags-residues}
Let $L$ be a finite pure simplicial complex whose realization is a connected topological manifold. Its facets have connected adjacency graph across codimension-one faces. The same assertion holds for every positive-dimensional simplex link. For any fixed partial flag, all full flags extending it are connected by changes at its missing ranks. These conclusions also hold for a finite closed pure pseudomanifold when it and every positive-dimensional simplex link are connected and the same link condition holds recursively.
\end{lemma}
\begin{proof}
We prove the facet assertion under the last stated conditions, by induction on dimension. A connected zero-dimensional complex is one point. In dimension one, an edge path in the connected graph joins its edges by consecutive incidences. In higher dimension the facets containing a vertex form the facet set of its link, and their adjacency graph is connected by induction. The one-skeleton of a connected complex is connected. Two adjacent vertices belong to a common facet, so the corresponding connected families of facets meet. All facets are therefore in one adjacency component. Applying the same argument to links proves the link version. A zero-dimensional ridge link has its two points, corresponding to the two incident top facets; the top flag change interchanges them.

For a triangulated topological manifold, local homology at the interior of each simplex gives the reduced homology of the link as that of the sphere of the expected dimension. In particular every positive-dimensional link is connected. The identity
\[
          \lk_{\lk_L\tau}(\rho)=\lk_L(\tau\cup\rho)
\]
gives the recursive condition. Thus the last formulation applies to the manifold case as well, without requiring the links to be topological spheres.

Finally fix a partial flag. Between two specified simplices, the possible completions are maximal chains in a Boolean interval. Such chains are connected by interchanging consecutive additions of vertices. The same argument applies below the first specified simplex. Above the largest specified simplex, the choices are flags in its link; the facet assertion joins its top simplices, and the Boolean-interval argument joins the flags within each one. These moves change only the missing ranks, proving the final assertion. For a regular simplicial cell complex the argument can be made after subdivision while retaining its face identities, and gives the same chamber-incidence conclusion.
\end{proof}

\begin{proposition}[The flag cascade of an admissible manifold]\label{prop-flags-cascade}
Let $X$ be a filtered $n$-manifold in Definition~\ref{def-flags-filtration}, with $n\geq1$, and let $F$ be its full flags. Its attachments have compatible finite colored simplex decompositions, with one top chamber per full flag. Their realization is $K_n(F)$, and the flag-changing maps are free involutions satisfying \eqref{eq-flags-group}. Forgetting all entries above rank $i$ induces a bijection from $F_i$ in \eqref{eq-flags-cascade} to the incidence-sensitive $i$-flags of $X$. Under this bijection, the boundary of every normalized $i$-cell is $B(i,O)$, and every $q_{i,O,j}$ is an isomorphism on each lower $j$-orbit onto its image orbit.
\end{proposition}
\begin{proof}
We first construct compatible decompositions without assuming the asserted quotient formula. The construction is by dimension, beginning with points. Assume the normalized cells below dimension $i$ have been decomposed, with the same decomposition on a cell each time it occurs as a boundary sheet. On the boundary of a normalized $i$-ball, the inverse-image filtration is admissible. Each of its open cells is a connected covering sheet over an open lower target cell. Lemma~\ref{lem-flags-sheet} identifies their normalized closed balls homeomorphically, respecting the lower filtrations. Pull back the chosen target decomposition by that homeomorphism. Its restrictions on lower faces agree with the decompositions already chosen there: both are the unique continuous extension of the same interior sheet map. This uniqueness is also what makes two successive incidence lifts agree with their composite.

The result is a compatible finite decomposition of the boundary sphere. Cone it from one new vertex of color $i$. A cone on that sphere is an $i$-ball, and a prescribed boundary parametrization extends to a parametrization of the normalized ball. Explicitly, choose any identification with a standard ball and extend the resulting boundary homeomorphism radially. The coned pieces are simplices with distinct colors; their faces carry the already constructed decompositions. Their images under the characteristic map glue by coordinate-preserving face identifications. Repeating this over the finite collection of cells completes the induction. In particular $X$ is the realization of a finite regular simplicial cell complex of these colored chambers. The procedure retains separate sheets even when they have the same target cells.

This complex is pure of dimension $n$. If a simplex were maximal in a smaller dimension, a point in its relative interior would have a sufficiently small neighborhood contained in that simplex, contradicting the local homology of an $n$-manifold. All flags in a normalized boundary likewise extend to flags of its full dimension, since that boundary is a sphere. The chambers are consequently indexed exactly by the full incidence flags of $X$.

Every codimension-one face of this decomposition has exactly two incident chambers. For faces inside a normalized cell this follows from the sphere boundary and the recursive coning; for faces at the top attachment it follows from local homology in $X$. More directly, if $k$ chambers meet along a codimension-one simplex, its transverse zero-dimensional link consists of $k$ points. The local manifold homology requires reduced $H_0$ of rank one, so $k=2$. Interchanging the two chambers gives the specified involution. A change at rank $i$ is determined by the adjacent retained entries and their sheet incidences. Changes at nonadjacent ranks affect disjoint intermediate choices, and hence commute. The compatibility of incidence lifts in the first paragraph ensures the same assertion when one of the changes is the top incidence. Each change is free because the two chamber incidences are distinct. Thus the flags carry the action \eqref{eq-flags-group}.

We next verify that the elementary facet identifications generate all lower-face identifications. Fix a colored face and consider its incident chambers. In an ordinary subdivision its transverse link has the homology-sphere link conditions coming from the local homology of $X$. Lemma~\ref{lem-flags-residues} makes the corresponding chamber residue connected by facet changes that retain that face. In codimension one the two chambers are joined by the corresponding involution. Thus any two chambers representing the same face are already identified by such changes, and no distinct face identity is identified. The map from $K_n(F)$ onto the colored decomposition of $X$ is a continuous bijection. Compactness and the Hausdorff property make it a homeomorphism.

Fix now an incidence-sensitive $i$-flag. Its colored simplex uses the initial colors $0,\ldots,i$. Its completions to full flags are connected by the facet changes in its normal residue, which are exactly $\sigma_{i+1},\ldots,\sigma_n$. Every such change preserves the initial flag. Therefore the fibres of forgetting the higher entries are precisely those higher-operator orbits. This proves \eqref{eq-flags-cascade} with all its lower operators; it is not extra data chosen for the construction.

The flags ending in one normalized $i$-cell form an orbit $O$ of the lower operators. For $i\geq2$ their adjacency is connected because its boundary is the connected sphere $S^{i-1}$ and Lemma~\ref{lem-flags-residues} applies. For $i=1$ the two endpoints are interchanged by $\sigma_0$. The boundary decomposition is therefore exactly $K_{i-1}(O)=B(i,O)$. A normalized boundary $j$-cell is a covering sheet over its target $j$-cell. Lemma~\ref{lem-flags-sheet} identifies their entire normalized closures, hence all their lower flags. In the quotient notation already proved, this is precisely the asserted orbitwise bijectivity of $q_{i,O,j}$.
\end{proof}

\section{The recognition criterion}\label{sec-flags-recognition}

We first state the classical topological test in the uniform form needed here, then prove that the finite cone construction has exactly the required filtration.

\begin{lemma}[The manifold test, including dimension four]\label{lem-flags-manifold}
For a finite pure $d$-dimensional ordinary simplicial complex $L$, its realization is a topological $d$-manifold without boundary if and only if $\mathcal M_d(L)$ of Definition~\ref{def-flags-linktest} holds.
\end{lemma}
\begin{proof}
For $d\geq3$, $d\ne4$, this is Edwards's Polyhedral--Topological Manifold Characterization Theorem \citep[Section~8, pp.~118--119]{Edwards1980}. In dimensions zero, one, and two the assertion follows respectively from discreteness, the degree-two graph condition, and the fact that every vertex link is a cycle. The dimension-four assertion is also classical; see Freedman's Corollary~1.3$'$ \citep{Freedman1982}. The following argument using three-dimensional Poincar\'e will also make the low-dimensional algorithm transparent.

Suppose first that $\mathcal M_4(L)$ holds. An edge link is a two-dimensional integral homology manifold with the homology of $S^2$. To see that it is a surface, a vertex link in it is a pure graph whose vertex links each consist of two points, and whose homology is that of $S^1$. The graph is therefore one cycle. Thus every point of the edge link has a disk neighborhood. The link is connected and its integral homology and the surface classification identify it with $S^2$ \citep[Theorem~4.12]{PutmanSurfaces}.

For a vertex $v$ of $L$, every vertex link in $\lk_L v$ is one of these edge links. Consequently $\lk_L v$ is a closed triangulated three-manifold. It is connected by its homology condition and simply connected by $\mathcal M_4$. Perelman's Poincar\'e theorem gives $\lk_L v\cong S^3$ \citep[Corollary~0.2(a)]{MorganTian2007}. The open star of $v$ is therefore an open four-ball. These stars cover $|L|$, proving sufficiency.

Conversely, suppose $|L|$ is a topological four-manifold. The local homology at an interior point of a simplex, computed in its product with the cone on its link, gives the stated integral homology of every link. To prove simple connectivity of a vertex link, take nested conical neighborhoods $U_\delta\subset U_\varepsilon$ of that vertex inside its open star. Their punctured versions are products of the link with intervals, and inclusion induces an isomorphism on fundamental groups. A manifold coordinate ball $V$ can be placed between them:
\[
                   U_\delta\subset V\subset U_\varepsilon.
\]
The punctured four-ball is simply connected. The isomorphism induced by $U_\delta\setminus\{v\}\subset U_\varepsilon\setminus\{v\}$ factors through this trivial fundamental group, so the link has trivial fundamental group. This argument uses a topological chart, not a PL chart or a locally flat stratum. It proves necessity and completes the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-flags-recognition}]
For necessity, Proposition~\ref{prop-flags-cascade} identifies the lower flag sets with $F_i$. Each normalized $i$-cell has boundary $B(i,O)$, which is an $(i-1)$-sphere; this proves (S). The closed-sheet homeomorphisms give (R). The same proposition identifies the underlying manifold with $K_n(F)$, so Lemmas~\ref{lem-flags-coordinate} and~\ref{lem-flags-manifold} give (M).

For sufficiency, we use induction on the positive dimension $n$. The zero-dimensional boundary case consists of finite sets of points. Form the spaces $X_i$ and their cone attachments as in Lemma~\ref{lem-flags-coordinate}. We show inductively in $i$ that the filtration of $X_i$ is admissible and that its $j$-flags are $F_j$ for $j\leq i$, with the indicated lower operators. The assertion begins with $X_0=F_0$.

Consider a new cone $CB(i,O)$. By (S) its base is a sphere, so the cone is a closed $i$-ball. We must verify the filtration of that base rather than merely its topology. Put $Q=O$ and, for $0\leq j\leq i-1$, put
\[
 D_j=Q/\langle\sigma_{j+1},\ldots,\sigma_{i-1}\rangle,
 \qquad \phi_j=q_{i,O,j}:D_j\longrightarrow F_j.
\]
Condition (R) says that $\phi_j$ is an equivariant bijection on each orbit of the lower $j$ operators. For $j\geq1$ and an orbit $U\subset D_j$ with image $V\subset F_j$, it consequently identifies
\[
                         K_{j-1}(U)\cong B(j,V).
\]
For $j\geq1$ this is a sphere by (S). Thus the lower sphere conditions for $Q$ are inherited from those for $F$.

The residual compatibility conditions are inherited as well. Indeed, for $j<\ell<i$, take a lower $\ell$-orbit $U\subset D_\ell$ and its image $V\subset F_\ell$. The equivariant bijection $U\to V$ induces a bijection after quotienting by $\sigma_{j+1},\ldots,\sigma_{\ell-1}$. The natural residual map to $D_j$, followed by $\phi_j$, is the natural residual map for $V$ to $F_j$. The latter is bijective on every lower $j$-orbit by (R), and $\phi_j$ is bijective on its image orbit. Hence the residual map to $D_j$ is itself bijective on each such orbit. This proves every instance of (R) for $Q$, including $j=0$.

If $i\geq2$, each of the $i$ operators on $Q$ is free. Otherwise the relative interior of a facet of a chamber in $K_{i-1}(Q)$ would have only one incident chamber, since at that point only the operator of its missing color acts. Its local homology would be that of a boundary point, contradicting $K_{i-1}(Q)\cong S^{i-1}$. These operators satisfy the distant commutations inherited from $F$. The sphere also satisfies the manifold condition by Lemma~\ref{lem-flags-manifold}. We may therefore apply the induction hypothesis in dimension $i-1<n$: the sphere $B(i,O)$ has an admissible filtration with lower flag sets $D_j$. When $i=1$, (S) simply says $Q$ has two points. Since it is a $\sigma_0$-orbit, $\sigma_0$ interchanges them, and the same conclusion is the two-point boundary of an interval. This handles the base of the dimension induction.

Now examine the attaching map $B(i,O)\to X_{i-1}$. For $j\geq1$, a normalized boundary $j$-cell indexed by $U\subset D_j$ is the cone on $K_{j-1}(U)$, and its target normalized cell is the cone on $B(j,V)$. The equivariant bijection $\phi_j|_U$ and unchanged coordinates identify these two cones homeomorphically, including their lower boundary faces. For $j=0$ the normalized cells are single points. Thus the attaching map is a disjoint union of homeomorphisms on each open target stratum. There are only finitely many cells, so it is a covering over each such stratum. It is finite on the whole boundary because it is a coordinate-preserving map of finitely many embedded simplices. It preserves cell dimensions, so the inverse-image filtration is exactly the admissible boundary filtration just constructed.

Consequently this is an admissible attachment in Definition~\ref{def-flags-filtration}. No identifications occur in the new cone's interior, by Lemma~\ref{lem-flags-coordinate}. Its $i$-flags are $O$; collecting the orbits gives $F_i$. Lower flags and operators agree with those in the already constructed filtration. This completes the induction in $i$ and also the sufficiency induction in $n$.

At the end, $X_n=K_n(F)$. By (M) and Lemma~\ref{lem-flags-manifold}, this is a compact topological $n$-manifold. The cone construction identifies all lower changes with the given operators. The top change is $\sigma_n$: two top chamber incidences over the same codimension-one flag are paired by $F\to F/\langle\sigma_n\rangle$, and the pairing is free. Hence the full flag set with all its operators is $F$.

Finally, the connected components of $K_n(F)$ are exactly the $G_n$-orbits. Chamber gluing never leaves an orbit. Within one orbit, a word in the generators joins the corresponding simplices by nonempty facets, so their union is connected. This proves the connectedness statement.
\end{proof}

\begin{proposition}[The known two-dart example as a filtration obstruction]\label{prop-flags-two-darts}
Let $F=\{a,b\}$ and let $\sigma_0=\sigma_1=\sigma_2$ be the transposition of $a,b$. Its individual generators are free and satisfy the cartographic relations. Its two-generator restrictions are the flag data of a one-vertex, one-edge circle, and its chamber space $K_2(F)$ is a two-sphere. Nevertheless it is not the flag set of an admissibly filtered surface. Conditions (S) and (R) fail at the lower quotient.
\end{proposition}
\begin{proof}
All three operators are the same transposition, so they are free involutions and $\sigma_0$ commutes with $\sigma_2$. Two labeled intervals with both corresponding endpoints identified form $K_1(F)\cong S^1$. They are the colored subdivision of a circle with one vertex and one loop edge. Likewise $K_2(F)$ consists of two triangles identified along their entire boundaries, which is the double of a disk and hence $S^2$.

However, $F_1=F/\langle\sigma_2\rangle$ is a singleton. The induced $\sigma_0$ fixes it. In a filtered surface, the edge flags are exactly this quotient by Proposition~\ref{prop-flags-cascade}. Every normalized interval has two distinct endpoints interchanged by $\sigma_0$, so such a singleton quotient is impossible. Equivalently the unique $B(1,O)$ is one point, failing (S). For (R), the lower $\sigma_0$-orbit in the two-point domain of $q_{2,F,1}$ maps to a singleton and is not bijective.

The two-dart system and its chamber sphere occur in \citep[Section~2.4, p.~9, and Figure~14, p.~16]{Alayrangues2008}. The contradiction here concerns the normalized-ball filtration in Definition~\ref{def-flags-filtration}; it does not contradict that broader chamber construction.
\end{proof}

The example also explains why recursively checking only the initial and terminal top residues misses essential data. Both two-generator restrictions give circles, but quotienting the full flag set first destroys a required pair of normalized endpoints. The permutations, quotient sizes, and chamber face counts $(3,3,2)$ can be checked directly from the two-element set. The complete proof above is independent of a program.

\section{The decision boundary}\label{sec-flags-decision}

This section proves Theorem~\ref{thm-flags-algorithms} with explicit attention to the input promises of the classical algorithms.

\begin{proposition}[Effective tests in the required low dimensions]\label{prop-flags-lowtests}
There are algorithms that, on arbitrary finite ordinary simplicial complexes, recognize $S^d$ for $0\leq d\leq3$, and decide $\mathcal M_d$ for $1\leq d\leq4$. The three-dimensional sphere step uses Thompson's algorithm only after verifying that the input is a closed three-manifold.
\end{proposition}
\begin{proof}
All simplex links and dimensions are finite combinatorial data. Integral reduced homology is computable from the augmented simplicial chain complex by Smith normal form; this computes torsion as well as free ranks. Purity can be checked by listing maximal simplices. Reject an input of the wrong dimension in each of the tests below.

For $S^0$, require exactly two points. For $S^1$, require a connected pure graph in which every vertex has degree two. For $S^2$, first require each vertex link to be a connected cycle, so that the input is a closed surface. Then require the input to be connected and to have the integral homology of $S^2$. The surface classification gives exactly the sphere \citep[Theorem~4.12]{PutmanSurfaces}.

For a three-dimensional complex, first require connectedness and check that every nonempty simplex link has the required integral sphere homology. Each vertex link is then a two-dimensional integral homology sphere whose own links satisfy the corresponding local conditions. The graph argument in Lemma~\ref{lem-flags-manifold} makes it a surface, and the preceding surface test makes it $S^2$. Thus the original complex is a connected closed three-manifold. On this verified input invoke Thompson's algorithm \citep[Theorem~1]{Thompson1994}, accepting exactly when it recognizes $S^3$. If the original complex was $S^3$, its connectedness and local homology pass the preliminary tests; hence the procedure is both sound and complete on arbitrary finite complexes.

For $\mathcal M_1$ and $\mathcal M_2$ only the finite homology tests are required. In dimension three those tests already make every vertex link $S^2$, so their simple connectivity follows. In dimension four, the homology tests make every edge link $S^2$, as in Lemma~\ref{lem-flags-manifold}. Each vertex link is therefore a closed three-manifold before its fundamental group is considered. Apply the three-sphere test to each such link. Perelman's theorem makes this equivalent to simple connectivity for these links \citep[Corollary~0.2(a)]{MorganTian2007}. Every stage terminates and uses the classical recognition theorem within its stated input class.
\end{proof}

The negative result requires one further verification. A chamber reconstruction of an arbitrary pseudomanifold can normalize its singularities, as Voevodsky points out in \citep[Section~3.5]{Voevodsky1990}. The suspensions below have the connected residues that prevent that loss of information.

\begin{lemma}[Flags recover these suspensions]\label{lem-flags-suspension}
Let $P$ be a connected closed triangulated $d$-manifold with $d\geq2$, and let
\[
                     L=P*\{a_-,a_+\}
\]
be its ordinary simplicial suspension. Let $F(L)$ be the full flags of $L$, with the ordinary rank-changing involutions. Then they are free involutions with distant commutation, and
\[
                       K_{d+1}(F(L))\cong|\sd L|\cong|L|.
\]
If $\pi_1(P)\ne1$, the suspension is not a topological $(d+1)$-manifold at either apex.
\end{lemma}
\begin{proof}
The complex $L$ is pure of dimension $d+1$. A codimension-one face is either a top simplex of $P$, lying in its two cones, or a cone on a codimension-one face of $P$, lying in the cones on its two incident top simplices. In either case it has exactly two incident top simplices.

A full flag is a chain $\tau_0\subsetneq\cdots\subsetneq\tau_{d+1}$ with $\dim\tau_i=i$. Below the top rank, there are exactly two intermediate faces between the two adjacent retained faces of the chain; the bottom-rank case is the two vertices of its retained edge. At the top rank use the two top simplices just described. Changing to the other choice gives a free involution. Nonadjacent changes leave each other's determining adjacent faces unchanged and therefore commute. The finite permutations can be computed directly from the face lists.

There is a continuous chamber map to $|\sd L|$, taking a full flag to its barycentric simplex. Its facet identifications are the prescribed involutions. To prove injectivity after the quotient, fix a partial flag. We must show that all its completions can be joined by changes at its missing ranks.

Every positive-dimensional simplex link in $P$ is connected by local manifold homology, and the same is true recursively by the link-of-link identity. The apex link in $L$ is $P$. For a face containing an apex, its link is the corresponding link in $P$. For a face contained in $P$, its link is the suspension of its link in $P$. These descriptions show that all positive-dimensional links of $L$ are connected, recursively, and that ridge links have two points. Also $L$ is connected. Lemma~\ref{lem-flags-residues} therefore gives connected facet adjacency in every needed residue.

Between the specified faces of the partial flag, the missing faces form Boolean intervals; their maximal chains are connected by adjacent interchanges. Above its largest specified face, the preceding link argument joins the top simplices, and the Boolean argument joins the flags inside each one. Thus all full flags above the partial flag are connected by the allowed changes. Exactly the points of a common barycentric face are consequently identified in the chamber quotient. The chamber map is a continuous bijection from a compact space to a Hausdorff space, and hence a homeomorphism. This proves the asserted identification for these suspensions without assuming it for arbitrary pseudomanifolds.

At an apex, conical neighborhoods $U_\varepsilon$ have punctured versions homeomorphic to $P\times(0,\varepsilon)$. Inclusions between them induce isomorphisms on $\pi_1$. If a manifold chart existed, a coordinate ball $V$ could be placed between two such neighborhoods,
\[
                   U_\delta\subset V\subset U_\varepsilon.
\]
Since $d+1\geq3$, the punctured ball is simply connected. The isomorphism on fundamental groups between the two punctured cones would factor through its trivial group, contradicting $\pi_1(P)\ne1$. This proves the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-flags-algorithms}]
First fix $1\leq n\leq4$. Check the input permutations for the involution, freeness and distant-commutation conditions. Compute the finite orbit sets $F_i$, the lower orbits $O$, and every map $q_{i,O,j}$. Condition (R) is then a finite bijectivity test on each lower orbit.

Construct the chamber spaces and their ordinary subdivisions using the face identities in Lemma~\ref{lem-flags-coordinate}. Each sphere in (S) has dimension at most three, so Proposition~\ref{prop-flags-lowtests} decides (S). The same proposition decides (M) in dimension at most four. Accept exactly when all three conditions pass. Theorem~\ref{thm-flags-recognition} proves soundness and completeness, and every step terminates. The procedure is a decision theorem; it asserts no complexity bound or new implementation of three-sphere recognition.

For the negative assertion, fix $n\geq6$ and write $d=n-1$. We use the following precise consequence of Novikov's theorem \citep[Section~10, pp.~169--171, Lemmas~1--2]{Novikov1974}. There is an effective family of connected closed triangulated smooth $d$-manifolds $P$, indexed by an undecidable family of finite group presentations, such that a trivial encoded group gives a standard $d$-sphere, while a nontrivial encoded group gives $\pi_1(P)\ne1$. In that construction the handlebody and its boundary have the encoded fundamental group; when the group is trivial the handlebody is a disk. Its boundary provides exactly the alternative just stated. Only this dimension-at-least-five result is used from the source.

Given $P$, construct its suspension $L$ and the finite set $F(L)$ of Lemma~\ref{lem-flags-suspension}. The construction is effective, and the resulting free involutions satisfy the required commutations. If $P\cong S^d$, then $|L|\cong S^n$. Its ordinary simplicial filtration is admissible: the normalized cells are simplices, their boundaries have the induced finite filtration, and each nonempty open-cell sheet is the usual face inclusion. Its full flags are $F(L)$, so the input is realizable.

If $\pi_1(P)\ne1$, Lemma~\ref{lem-flags-suspension} says that $K_n(F(L))\cong|L|$ is not a manifold. By the necessity part of Theorem~\ref{thm-flags-recognition}, every possible filtered-manifold realization of those same flags would have underlying space $K_n(F(L))$. Hence no such realization exists. A decision procedure in this fixed dimension $n$ would distinguish the two alternatives in Novikov's family, which is impossible. This proves undecidability for every $n\geq6$.
\end{proof}

Theorem~\ref{thm-flags-recognition} is a finite topological criterion in every dimension, but its conditions need not be algorithmically decidable. Theorem~\ref{thm-flags-algorithms} separates those two meanings of recognition.

\section{Maps of the complete incidence cascade}\label{sec-flags-cascade}

We prove Theorem~\ref{thm-flags-cascade-maps} before specializing to manifolds. The dimension-by-dimension coning construction in Proposition~\ref{prop-flags-cascade} uses the ambient manifold condition only for the top involution and the formula expressing lower flags as quotients of full flags. The normalized-cell decompositions themselves require only admissibility. We record the resulting coordinate fact explicitly.

\begin{lemma}[Coordinates for arbitrary admissible filtrations]\label{lem-flags-general-coordinates}
Every finite admissibly filtered space has compatible colored chamber decompositions on its normalized cells. For a normalized $i$-cell with internal flag orbit $O$, its boundary is $K_{i-1}(O)$ and its normalized closure is the cone on this boundary. The attaching maps preserve simplex coordinates. An equivariant bijection between internal orbits induces a homeomorphism between their normalized boundaries. If the bijections commute with all lower incidence transitions, their coned homeomorphisms commute with the attaching maps.
\end{lemma}
\begin{proof}
Proceed by dimension. A normalized interval has two endpoints. At the next stage the boundary of each normalized ball is an admissibly filtered sphere of lower dimension. The finite-sheet lemma identifies each of its normalized open-cell sheets, together with its closure, with the corresponding lower target cell. Pull back the already chosen chamber coordinates and cone the resulting boundary decomposition. Uniqueness of the closed-sheet extension makes these choices agree on lower incidences. This is the first paragraph of Proposition~\ref{prop-flags-cascade}, without any use of an ambient manifold.

The normalized boundary is itself a sphere. Its flags are transitive under its changes, by the normal-residue argument, and its colored chamber space is therefore $K_{i-1}(O)$. The coordinate quotient lemma shows directly that an equivariant bijection of $O$ gives a boundary homeomorphism with inverse induced by the inverse bijection. On each lower face, compatibility with transitions gives exactly the target attaching map, with the same coordinates. These face identities prove the last assertion.
\end{proof}

\begin{lemma}[Admissible maps and their normalized lifts]\label{lem-flags-map-lifts}
An admissible map $f:X\to Y$ induces a cascade map which is bijective on every internal orbit onto its image. Each source normalized cell has a unique lift of $f$ to the corresponding target normalized cell, and this lift is a homeomorphism respecting all normalized incidences. The induced cascade map is constant along an isotopy of admissible maps.
\end{lemma}
\begin{proof}
Every stratum is a disjoint union of its open cells. The image of a connected open source cell is in one target cell. Its restriction is a connected covering of an open ball, so it is a homeomorphism. Write $\alpha:D^i\to X$ and $\beta:D^i\to Y$ for the source and target characteristic maps. The interior lift is $\beta^{-1}f\alpha$, where the inverse is taken on the target open cell. Lemma~\ref{lem-flags-sheet}, applied to the finite maps $f\alpha$ and $\beta$, extends it uniquely to a homeomorphism of normalized closed balls. The identity $\beta\bar h=f\alpha$ shows that it preserves the pullback filtration.

On each normalized boundary cell the same argument applies in lower dimension. Uniqueness makes the successive lifts commute with the incidence transitions. A normalized-ball homeomorphism maps its incidence flags bijectively and commutes with every internal change. Thus the lifts give precisely the asserted cascade map.

For a jointly continuous family $f_t$, the product of a source open cell with $I$ is connected. Its image stays in one target component of the stratum. The interior lifts consequently form a continuous family. Lemma~\ref{lem-flags-parameter} makes their closed-ball extensions jointly continuous. Repeating the argument on the normalized boundaries shows that each boundary open cell stays in one component of the corresponding normalized target stratum. Induction on dimension therefore keeps every incidence flag fixed throughout the parameter interval. This proves constancy of the cascade map.
\end{proof}

\begin{lemma}[Homeomorphisms fixing incidence flags]\label{lem-flags-flag-isotopy}
Let $X$ be a finite admissibly filtered space. A filtration-preserving self-homeomorphism $h$ inducing the identity on all incidence flags is isotopic to the identity through such self-homeomorphisms.
\end{lemma}
\begin{proof}
We construct the isotopy by increasing cell dimension. Vertices are fixed. Suppose the map has already been made the identity on $X_{i-1}$. On a normalized $i$-cell its lift is a homeomorphism preserving every boundary incidence. Its restriction to a normalized boundary open cell is the identity: the characteristic map is injective there, the underlying points in $X_{i-1}$ are fixed, and the specified incidence is fixed. Those open cells cover the normalized boundary, so the lifted boundary map is the identity.

A homeomorphism $a:D^i\to D^i$ fixed on $\partial D^i$ has an isotopy to the identity relative to that boundary. In unit-ball coordinates an isotopy from the identity to $a$ is
\[
 A_t(x)=
 \begin{cases}
 t\,a(x/t),&\|x\|\leq t,\quad t>0,\\
 x,&\|x\|\geq t,
 \end{cases}
 \qquad A_0(x)=x.
\]
The formulas agree on $\|x\|=t$, every $A_t$ is a homeomorphism, and $\|A_t(x)-x\|\leq2t$ on the moving region proves continuity at $t=0$. Reversing this isotopy removes the map on the cell. The isotopies for the finitely many $i$-cells glue because they are stationary on the boundary.

Here is the extension over higher cells, including its initial value. Suppose an isotopy on the lower skeleton fixes every incidence flag, and let $J_{c,t}$ be its normalized lift on a lower cell $c$. For a boundary incidence $b$ over $c$, let $a_b:D_b\to D_c$ be the closed-sheet homeomorphism of Lemma~\ref{lem-flags-sheet}. The required action on that normalized boundary cell is
\[
                         a_b^{-1}J_{c,t}a_b.
\]
It depends continuously on $t$ by Lemma~\ref{lem-flags-parameter}. These actions agree on lower intersections: the incidence flag specifies the same lower sheet, and equality can be checked after its injective map onto the corresponding open lower cell. Induction on the boundary-cell dimension therefore glues them to a boundary isotopy $k_t$ of the higher normalized ball. This argument uses the individual incidence sheets, not a covering homotopy assertion across all boundary strata at once.

If $a$ is the prescribed initial homeomorphism on that ball, then $k_0=a|_{\partial D}$. Fix an identification of the ball with the cone on its boundary, and write $C(k)$ for radial extension. The family
\[
                       C(k_t)\,C(k_0)^{-1}a
\]
extends $k_t$ and begins at $a$. It consists of ball homeomorphisms and preserves every boundary incidence. Iterating this construction over the finite remaining dimensions extends the skeleton isotopy to all of $X$. Applying the relative-boundary construction successively in each dimension then makes the map the identity on all of $X$. Every step preserves the filtration and fixes incidence flags, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-flags-cascade-maps}]
Necessity and isotopy invariance are Lemma~\ref{lem-flags-map-lifts}. Conversely, suppose the cascade map has the stated orbitwise bijectivity. Choose the compatible conical coordinates of Lemma~\ref{lem-flags-general-coordinates}. On each normalized cell use the boundary homeomorphism induced by its internal-orbit bijection and cone it. The transition identities ensure compatibility with the lower attaching maps. Thus these maps descend and glue to a continuous map $f:X\to Y$.

Each source open cell maps homeomorphically to its designated target open cell and has the same dimension. There are finitely many source cells. A target point can therefore have only finitely many inverse images, at most one in each source open cell. The map is finite, its inverse-image filtration is the required one, and on each stratum it is a disjoint union of homeomorphisms onto components. Hence it is admissible and induces the given cascade map.

Let $f,g$ induce the same cascade map. For a source cell $e$, their normalized lifts $\bar f_e,\bar g_e$ have the same normalized target cell. Put $h_e=\bar g_e^{-1}\bar f_e$. This is a homeomorphism of the normalized source cell. On a boundary incidence, both lifts have the same target incidence because their cascade maps agree. Within that incidence their restrictions are exactly the lifts of the lower-cell maps. Cancelling the target normalized lift thus shows that $h_e$ agrees there with the lift of the already defined lower-cell map $h$. This argument begins at vertices and proves by induction that all $h_e$ glue to a continuous map $h:X\to X$ fixing every incidence flag. Their inverses glue by the same argument, so $h$ is a self-homeomorphism and $f=g h$.

This $h$ is unique. Any self-homeomorphism fixing the incidence flags preserves each open source cell, and $g$ is injective on that cell. Thus $g h=f$ determines $h$ pointwise on every open cell, which together cover $X$.

Lemma~\ref{lem-flags-flag-isotopy} gives $h_t$ from $h$ to the identity. Then $g h_t$ is an isotopy of admissible maps from $f$ to $g$: precomposition by a filtration-preserving homeomorphism preserves all defining conditions. Finally, different cascade maps cannot be isotopic by Lemma~\ref{lem-flags-map-lifts}. This proves existence, uniqueness, and the stronger factorization assertion.
\end{proof}

\section{The corrected category of full flags}\label{sec-flags-fullflags}

\begin{lemma}[Top-residue bijectivity propagates]\label{lem-flags-top-propagation}
Let $F,F'$ satisfy \textup{(S)} and \textup{(R)}, and let $\phi:F\to F'$ be $G_n$-equivariant and satisfy \eqref{eq-flags-top-bijection}. Its induced maps $\phi_i:F_i\to F_i'$ are bijective on every lower internal orbit onto its image orbit.
\end{lemma}
\begin{proof}
Equivariance gives well-defined maps on the higher-operator quotients $F_i$. Fix an internal orbit $V\subset F_i$ and a representative full flag $a$ above it. Let $P$ be the orbit of $a$ under $\sigma_0,\ldots,\sigma_{n-1}$. In
\[
             P/\langle\sigma_{i+1},\ldots,\sigma_{n-1}\rangle
\]
take the lower internal orbit $U$ containing the image of $a$. By (R), the natural map $U\to V$ is bijective. The equivariant bijection $P\to\phi(P)$ descends to a bijection of these quotient sets and hence of $U$ onto its image $U'$. The target (R) identifies $U'$ bijectively with the image orbit $V'\subset F_i'$. The commutative square of these maps shows that $\phi_i|_V$ is a bijection. For $i=n$ the assertion is the hypothesis, and for $i=0$ it states bijectivity on singleton orbits. This proves every case.
\end{proof}

\begin{lemma}[The two sides of a codimension-one stratum]\label{lem-flags-two-sides}
An admissible map between filtered $n$-manifolds commutes with the top flag involution if and only if it is a local homeomorphism on $X\setminus X_{n-2}$.
\end{lemma}
\begin{proof}
It is already a local homeomorphism on each top open cell. Near a point of an open $(n-1)$-cell, the normalized chamber decomposition consists of two half-neighborhoods glued along their common open boundary. There are exactly two incidences, by the local manifold homology argument in Proposition~\ref{prop-flags-cascade}. The normalized lifts of an admissible map are homeomorphisms on the closed cells. Near the point each therefore sends its own half-neighborhood homeomorphically onto a target half-neighborhood, with the same map on the separating stratum.

The top involution exchanges the two incidences. Commuting with it means that their images are the two distinct target incidences. In that case the two half-neighborhood homeomorphisms glue to a neighborhood homeomorphism; one may restrict their images to a common smaller neighborhood to make the gluing explicit. If they have the same target incidence, points on the two source sides near the separating stratum have coincident target images. The map is not locally injective and hence is not a local homeomorphism. These alternatives prove the equivalence. For $n=1$, the same argument uses the two half-intervals at a vertex.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-flags-maps}]
Theorem~\ref{thm-flags-recognition} identifies the objects. A restricted admissible map induces a cascade map with orbitwise bijections, by Lemma~\ref{lem-flags-map-lifts}, and its full flag map also commutes with the top change, by Lemma~\ref{lem-flags-two-sides}. It therefore defines a target morphism. The flag map depends only on the isotopy class. Composition of admissible maps is admissible; the same holds for the restricted condition, since a point outside the codimension-two skeleton maps outside that skeleton. Compositions of the specified isotopies are jointly continuous. Thus the source is a category and the flag construction is a functor.

Conversely, an equivariant full-flag map satisfying \eqref{eq-flags-top-bijection} descends to an orbitwise bijective cascade map by Lemma~\ref{lem-flags-top-propagation}. Theorem~\ref{thm-flags-cascade-maps} gives an admissible realization, unique up to admissible isotopy. Its top equivariance makes that realization restricted. The uniqueness isotopy there is obtained by precomposition with filtration-preserving homeomorphisms. Such precomposition preserves the restricted condition, so uniqueness also holds in the restricted isotopy category. This proves fullness and faithfulness.

The conical coordinate construction realizes every target object and every target morphism, and respects composition because it leaves the simplex coordinates unchanged. The coordinate homeomorphisms for an arbitrary admissible filtration give the natural object identifications; compatibility of their flags and faithfulness gives naturality up to isotopy. These constructions are quasi-inverse. In particular, different choices of ball parametrizations induce the identity flag map and hence isomorphic filtered realizations, with a unique resulting morphism class. This proves the equivalence.
\end{proof}

\section{The three morphism obstructions}\label{sec-flags-obstructions}

\begin{proposition}[A stratum-covering map can fold]\label{prop-flags-fold}
The circle map in Theorem~\ref{thm-flags-obstructions}\textup{(1)} is admissible and surjective on each stratum, but its full flag map is not equivariant.
\end{proposition}
\begin{proof}
Let the source have vertices $v_0,\ldots,v_5$ cyclically and the target have vertices $0,1,2$. Assign the successive images
\[
                    0,1,2,0,2,1,0
\]
to the vertices of the closed six-edge walk, and map each edge monotonically homeomorphically onto the target edge joining its endpoint images. The three target open edges each have two source open edges above them. Thus the map on the open one-stratum is a covering, and the map on the zero-stratum is a map of finite discrete sets. Every fibre is finite and vertices pull back exactly to vertices. This proves admissibility and the stated surjectivity.

At $v_0$, the two incident source edges both map to the target edge joining $0$ and $1$. Their incidence flags are interchanged by the source top involution, whereas their images are the same target incidence. The target top involution changes that incidence to the one on the other edge at $0$. Equivariance fails. The same phenomenon occurs at $v_3$. Equivalently, the local map folds its two half-intervals onto the same side. The total oriented degree is zero, so it is not a covering of circles.
\end{proof}

\begin{proposition}[Equivariance does not fill a normalized cell]\label{prop-flags-polygon-map}
Let $X_p$ be two closed $p$-gons glued along their boundaries, $p\geq3$, filtered by their vertices, edges, and two open faces. For $q\mid p$, $p>q\geq3$, the reduction map of flags $F_p\to F_q$ is equivariant but is induced by no admissible map $X_p\to X_q$.
\end{proposition}
\begin{proof}
Write
\[
 F_p=\{(i,\epsilon,f):i\in\Z/p\Z,
                         \epsilon,f\in\{0,1\}\},
\]
where $i$ is an edge, $\epsilon$ selects one endpoint, and $f$ one face. The flag changes are
\begin{align*}
 \sigma_0(i,\epsilon,f)&=(i,1-\epsilon,f),\\
 \sigma_1(i,0,f)&=(i-1,1,f),&
 \sigma_1(i,1,f)&=(i+1,0,f),\\
 \sigma_2(i,\epsilon,f)&=(i,\epsilon,1-f).
\end{align*}
They are free involutions and $\sigma_0$ commutes with $\sigma_2$. Reduction of $i$ modulo $q$ commutes with all three formulas, so it defines a $G_2$-equivariant map. Both objects are admissibly filtered spheres, being doubles of closed disks with embedded polygonal boundary cells.

If an admissible map induced this flag map, one source open face would map homeomorphically onto its target open face. Lemma~\ref{lem-flags-sheet} would extend it to a homeomorphism of the normalized closed disks. Its boundary map would therefore be a circle homeomorphism, of degree $1$ or $-1$. The stipulated flags instead send successive edge indices cyclically modulo $q$, with both endpoints in the indicated order, so the boundary has degree $p/q>1$. This is impossible. The same contradiction is visible in \eqref{eq-flags-top-bijection}: a top-cell orbit has $2p$ elements and its target has $2q$ elements. The flag map is not bijective on this orbit.
\end{proof}

\begin{proposition}[The literal classical functor has a kernel]\label{prop-flags-js}
Under the actual-map convention in Section~2 of \citet{JonesSingerman1978}, the dart-permutation functor is not faithful. Hence the particular functors in their Proposition~5.5 cannot give equivalences under that literal convention without further identification or restriction of morphisms.
\end{proposition}
\begin{proof}
Take a cellular map on an oriented sphere and a closed disk contained in one open face. Choose a nonidentity orientation-preserving homeomorphism supported in that disk. For example, in polar coordinates on the disk use
\[
       (r,\theta)\longmapsto(r,\theta+c(1-r)),\qquad
                         0<c<\pi,
\]
and extend by the identity outside it. This is continuous at the centre, fixes the boundary, and has the inverse given by subtracting the same angle. It is isotopic to the identity by replacing $c$ with $tc$, so it preserves orientation. It fixes the entire embedded graph and all its darts, yet is a nonidentity topological map automorphism. It is a covering of degree one, so it satisfies in particular the allowed branched-cover convention of that source.

The identity and this homeomorphism are therefore distinct source morphisms with the same dart permutation. The functor is not faithful, whereas every equivalence of categories is faithful. This proves the claim about the literal functors. Jones and Singerman's Corollary~3.2 already describes the kernel of the automorphism homomorphism in terms of fixing the darts; the example is consistent with that assertion. The correction concerns interpreting the functors in Proposition~5.5 without an accompanying quotient, not the preceding object correspondence. Our isotopy quotient identifies the displayed pair, and Theorem~\ref{thm-flags-cascade-maps} proves that it identifies exactly the kernel for the finite normalized-ball category.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-flags-obstructions}]
The three assertions are Propositions~\ref{prop-flags-fold}, \ref{prop-flags-polygon-map}, and~\ref{prop-flags-js}, respectively.
\end{proof}

The distinction between map classes matters in the second example. A map of disks of boundary degree greater than one can be realized by allowing an interior branch point. The open-face covering condition excludes exactly that possibility here. It would therefore be incorrect to use Proposition~\ref{prop-flags-polygon-map} as a contradiction to a theorem permitting face-interior branching.

\section{What remains open}

Dimension five lies between the two proved algorithmic ranges. The positive proof stops when the normalized-boundary tests reach dimension four and when the manifold test requires simple-connectivity decisions for four-dimensional link complexes. The negative proof needs a hard manifold of dimension at least five as an apex link, which raises the ambient dimension to at least six. Neither argument decides the five-dimensional case, and no equivalence with a separate four-sphere recognition problem is asserted here.

Theorems~\ref{thm-flags-maps} and~\ref{thm-flags-cascade-maps} resolve the finite map classification after the source and target morphisms are specified precisely. The adjunction suggested on cote~76, scan~41, involves a broader category and is not proved here. Nor do we extend the results to infinite cell collections or boundary maps with infinite fibres: the compact finite-fibre argument is essential to the normalized-sheet and parameter lemmas.

Finally, requiring every normal link to be a sphere would impose a stronger condition than (M). The double-suspension phenomenon described in \citep[Section~8, pp.~118--119]{Edwards1980} gives topological manifolds with nonspherical lower links. The present criterion deliberately keeps topological manifolds and the archive's finite-ball filtration, with no additional PL condition.

\section*{Method and records}

\emph{Who did what.} The mathematics and text were produced on 2 December 2026 and revised on 3 December 2026 by GPT-6 Astra (OpenAI), ChatGPT Pro mode. On 4~December~2026 the abstract, the opening of the first section and this section were rewritten by Claude Fable~5.2 (Anthropic) at effort max, without change to any statement or proof. This paper belongs to \emph{Shapes and stratifications, II: combinatorial geometry and topology, conformal surgery, and his teaching}. No human has checked the paper.

\emph{Checks.} The new main statements and a reconstruction of all main results were recorded and frozen separately before a same-model referee read the proofs. The subsequent full review includes the manuscript, the designated archival transcription and its relevant reading audits, primary-source passages, and explicit finite checks. An additional same-model reading checked the normalized-sheet arguments and the full morphism classification. The finite checks enumerate circle walks and polygon flag maps, including deliberately folded and nondivisible controls. They supplement the proofs of the explicit obstructions and do not establish the general classification by enumeration. Classical recognition and undecidability theorems are cited inputs, not programs implemented here.

\emph{Records.} The checking record identifies the exact versions and distinguishes the checks claimed for an earlier unposted version from the checks performed for this paper. Full program inputs, outputs, isolated replay records, and the distinction between those checks and the classical algorithmic results accompany the paper. Programs, certificates, and checking records are prepared for the \href{\workbenchurl}{series workbench}. The records repository is \url{\recordurl}; no workbench identifier or deposit is claimed before one has been assigned. Our text is dedicated to the public domain under CC0~1.0.

\begingroup\raggedright

\endgroup
\end{document}